\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\def\@settitle{\begin{center}\baselineskip18\p@\relax\normalfont\Large\bfseries\boldmath\@title\end{center}}
\def\@setauthors{\begin{center}\normalfont\normalsize\authors\\[3pt]\small Toronto, Canada\quad\texttt{manvirjaswal@icloud.com}\quad\url{https://manvirjaswal.github.io}\\[3pt]\@date\end{center}}
\def\@adminfootnotes{}
\def\@secnumfont{\bfseries}
\def\section{\@startsection{section}{1}\z@{.7\linespacing\@plus\linespacing}{.5\linespacing}{\normalfont\bfseries\boldmath}}
\makeatother
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\dv}{div}

\begin{document}

\title[{A remark on the density of blow-up data}]{A remark on the density of blow-up data for the Navier--Stokes equations}
\author{Manvir Jaswal}
\date{November 21, 2026}
\hypersetup{pdftitle={A remark on the density of blow-up data for the Navier--Stokes equations},pdfauthor={Manvir Jaswal}}

\begin{abstract}
Alp\"oge and Buckmaster have shown that a nonzero smooth backward discretely self-similar solution of the Navier--Stokes equations with the decay of a Type~I singularity gives smooth data on $\mathbb T^3$ whose solutions blow up in finite time. We show that, given such a solution, their construction yields smooth data that equal a given smooth divergence-free field $b$ on $\mathbb T^3$ outside a prescribed ball and converge to $b$ in $L^p$ for every $1\le p<3$ and in $H^s$ for every $s<1/2$, with solutions that blow up at times tending to zero. Smooth data whose solutions blow up in finite time are therefore dense among the divergence-free fields of these spaces. The ranges cannot be extended to $p=3$ or $s=1/2$. By the theory of Koch and Tataru, for every time before the solution from $b$ ceases to be smooth, data close enough to $b$ in $L^3$, $\dot H^{1/2}$ or $\mathrm{BMO}^{-1}$ remain smooth up to that time, and for all times if that solution is global.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Alp\"oge and Buckmaster \cite{AB} prove that smooth solutions of the Navier--Stokes equations can blow up in finite time, on $\R^3$ from compactly supported data and on $\T^3=\R^3/\Z^3$. Their Theorem~1.1 derives the blow-up from a profile, a nonzero smooth backward discretely self-similar solution with the decay of a Type~I singularity, and their Section~7 obtains one from a certificate. We use only their proof of Theorem~1.1, and a profile is the hypothesis of \cref{thm:main} below. With viscosity $\nu>0$ the equations are
\begin{equation}\label{eq:ns}
\partial_tu+(u\cdot\nabla)u=\nu\Delta u-\nabla p,\qquad \dv u=0.
\end{equation}
Smooth solutions are those of \cite[Subsection~1.1]{AB}, periodic on the torus. On $\T^3$ any two with the same datum agree, and the \emph{lifespan} $T_*(a)\in(0,\infty]$ of a smooth divergence-free field $a$ is the length of the largest interval $[0,T)$ on which there is one with datum $a$. If $w$ is a smooth solution with $\nu=1$ on $[0,T)\times\T^3$ and $m,x_0\in\R^3$, then $m+\nu\,w(\nu t,x-x_0-mt)$ is one with viscosity $\nu$ on $[0,T/\nu)\times\T^3$, and conversely. This change of variables multiplies lifespans by $\nu^{-1}$ and the constants of bounds $c\,(T-t)^{-1/4}\le\|\nabla w(t)\|_{L^2}\le C\,(T-t)^{-1/4}$ by $\nu^{3/4}$.

We recall the terms of \cite[Subsection~1.1]{AB}, at viscosity one. Let $S>0$ and let $R$ be a linear isometry of $\R^3$. A \emph{profile} with period $S$ and isometry $R$ is a pair $(W,q)$ of smooth functions $W\colon\R\times\R^3\to\R^3$, not identically zero, and $q\colon\R\times\R^3\to\R$ such that, on $\R\times\R^3$ and for a constant $C_W$,
\begin{gather*}
\partial_sW+\tfrac12W+\tfrac12(y\cdot\nabla)W-\Delta W+(W\cdot\nabla)W+\nabla q=0,\qquad \dv W=0,\\
W(s+S,y)=RW(s,R^{-1}y),\quad |W(s,y)|\le C_W(1+|y|)^{-1},\quad |\nabla W(s,y)|\le C_W(1+|y|)^{-2}.
\end{gather*}
For $T>0$ the field
\begin{equation}\label{eq:ustar}
u^*_T(t,x)=(T-t)^{-1/2}\,W\Bigl(\log\frac{T}{T-t},\frac{x}{\sqrt{T-t}}\Bigr)\qquad(t<T,\ x\in\R^3)
\end{equation}
then solves \eqref{eq:ns} with $\nu=1$ on $(-\infty,T)\times\R^3$. Let $B_r$ be the open ball of radius $r$ about~$0$. On $\R^3$, \cite[Theorem~1.1]{AB} gives a smooth, compactly supported, divergence-free datum (we write $C^\infty_{c,\mathrm{div}}$ for the space of such fields) whose smooth solution $u$ with $\nu=1$ has finite energy and $c\,(1-t)^{-1/4}\le\|\nabla u(t)\|_{L^2}\le C\,(1-t)^{-1/4}$; on the torus it reads as follows.

\begin{theorem}[{Alp\"oge--Buckmaster \cite[Theorem~1.1]{AB}}]\label{thm:AB}
Suppose that there exists a profile $(W,q)$. Then there are $T\in(0,1]$, a divergence-free datum in $C^\infty(\T^3;\R^3)$, a smooth solution $u^{\mathrm{per}}$ of \eqref{eq:ns} with $\nu=1$ on $[0,T)\times\T^3$ with this datum, a number $\kappa\in(0,\frac14)$ and constants $0<c\le C$ such that, for $0\le t<T$,
\[
c\,(T-t)^{-1/4}\le\|u^{\mathrm{per}}(t)\|_{H^1(\T^3)}\le C\,(T-t)^{-1/4},\quad \|u^{\mathrm{per}}(t)-u^*_T(t)\|_{H^1(B_{1/16})}\le C\,(T-t)^{\kappa-1/4}.
\]
\end{theorem}

We show that such data approach any smooth divergence-free field in supercritical norms.

\begin{theorem}\label{thm:main}
Suppose that there exists a profile. Let $\nu>0$, let $b$ be a smooth divergence-free field on $\T^3$, and let $B\subset\T^3$ be an open ball. Then there are smooth divergence-free fields $u_n$ on $\T^3$ with $u_n=b$ outside $B$ such that $u_n\to b$ in $L^p(\T^3)$ for every $1\le p<3$ and in $H^s(\T^3)$ for every $s<\frac12$, whose lifespans $T_n=T_*(u_n)$ tend to $0$, and whose solutions $u^{(n)}$ satisfy
\[
c\,(T_n-t)^{-1/4}\le\|\nabla u^{(n)}(t)\|_{L^2(\T^3)}\le C\,(T_n-t)^{-1/4}\qquad(0\le t<T_n),
\]
where $0<c\le C$ depend only on the profile and on $\nu$.
\end{theorem}

Since smooth divergence-free fields are dense in those of $L^p(\T^3)$, $1\le p<3$, and of $H^s(\T^3)$, $s<\frac12$, so are smooth data whose solutions blow up at this rate before any given time.

\subsection*{Idea of the proof}
A blow-up that survives small changes of its datum in $\dot H^1$, up to finitely many directions, can be inserted at a small scale into any smooth field $b$, since $b$ at the scale of the profile is small in $\dot H^1$. On $\R^3$, \cref{thm:main} holds for $b\in C^\infty_{c,\mathrm{div}}(\R^3)$, with blow-up times in place of lifespans. Indeed, let $\bar u_D(0)$ be $W(0,\cdot)$ cut off at the radius $D$ through a vector potential \cite[(5.1)]{AB}, and put $w_0=\bar u_D(0)+r\,b(r\,\cdot)$. Since $\|\nabla(r\,b(r\,\cdot))\|_{L^2}=r^{1/2}\|\nabla b\|_{L^2}$, \cite[Lemma~5.1]{AB} puts $w_0$ in the ball about $W(0,\cdot)$ of \cite[Proposition~2.1]{AB} for $D$ large and $r$ small. That proposition gives $\gamma_r\in E$, with $\|\nabla\gamma_r\|_{L^2}\le C+\varepsilon_0$ in its notation by the second bound of \cite[(2.5)]{AB} at $t=0$, and a solution from $w_0+\gamma_r$, smooth by \cite[Lemma~2.3]{AB}. The rescaling $u\mapsto r^{-1}u(r^{-2}t,r^{-1}x)$ turns it into a solution from $b$ plus the packet $\bar u_D(0)+\gamma_r$ at the scale $r$.

On the torus they work at blow-up time $1$ on $\T^3_L=\R^3/L\Z^3$, with $L$ large, and return to $\T^3$ by the dilation $u\mapsto Lu(L^2t,Lx)$ \cite[Subsection~1.3]{AB}. Their approximate solution $u^a$ is the periodization of $u^*_1$ cut off at the radius $L/8$, and a contraction about $u^a$ gives a solution once the datum is corrected in a fixed space $E$ of finite dimension \cite[Subsection~6.4]{AB}. The lemma behind the contraction, \cite[Lemma~4.8]{AB}, also allows any change $\chi$ of the datum that is small in $\dot H^1$ on a period cell $Q_L$. They take $\chi=0$ \cite[(6.17)]{AB}, so that \cite[Proposition~2.2]{AB} gives one datum, and we need the lemma itself. For $b$ of mean zero we prescribe
\begin{equation}\label{eq:chi}
\chi=b_L+\Pi_L\bigl(\bar u_D(0)-\bar u_{L/8}(0)\bigr),\qquad b_L(y)=L^{-1}b(y/L),
\end{equation}
where $\Pi_L$ is periodization, $\bar u_{L/8}(0)$ is the same cutoff of $W(0,\cdot)$ at the radius $L/8$, and $D$ is a large fixed radius. The datum becomes $b_L+\Pi_L(\bar u_D(0)+\gamma)$ with $\gamma\in E$: the field $b$ at the scale of the profile, unchanged, plus one packet in each period cell. After the dilation the datum is $b$ plus the periodization of $h_r=r^{-1}h(\cdot/r)$, where $r=1/L$ and $h=\bar u_D(0)+\gamma$ lies in a bounded set of fields supported in one ball, and, for $s\ge0$,
\begin{equation}\label{eq:scaling}
\|h_r\|_{L^p(\R^3)}=r^{3/p-1}\|h\|_{L^p(\R^3)},\qquad \|h_r\|_{\dot H^s(\R^3)}=r^{1/2-s}\|h\|_{\dot H^s(\R^3)}.
\end{equation}
The exponents are positive exactly when $p<3$ and $s<\frac12$, and the blow-up time is $r^2$.

The field $b_L$ needs no cutoff. Its interactions with $u^a$ and with itself are terms of the equation that the contraction solves, and only its size enters, which is small because $\dot H^1$ is subcritical: $\|\nabla b_L\|_{L^2(Q_L)}=L^{-1/2}\|\nabla b\|_{L^2(\T^3)}$.

The radius $D$ is fixed for two reasons. With the cutoff at $L/8$ the datum on $\T^3$ equals $u^*_{T}(0)$, $T=L^{-2}$, on $B_{1/16}$ away from a ball of radius of order $1/L$ \cite[Subsection~6.4]{AB}, so that the change of the datum is spread over a ball of fixed radius; with $D$ the packet lies in a ball of radius of order $D/L$. And \cite[Lemma~5.1]{AB} allows $\|\bar u_{L/8}(0)\|_{L^2}$ to be of order $L^{1/2}$, which the dilation turns into order one in $L^2(\T^3)$, while $\|\bar u_D(0)\|_{L^2}$ is bounded.

For the equations with an external force, Cao, Chi and Nie \cite[Theorems~3.1 and~4.1]{CCN} found the same threshold: at fixed viscosity and zero initial velocity, the smooth forces producing breakdown by a given time are dense in the topology of $L^1_tH^s_x$, on $\T^3$ and on $\R^3$, exactly when $s<\frac12$; their constructions change the force, and here there is none.

At $p=3$ and $s=\frac12$, and in $\mathrm{BMO}^{-1}$, the norms are invariant under the scaling of \eqref{eq:ns}, and the theory of Koch and Tataru \cite{KT} gives stability in place of density. On $\T^3$ we take these norms on fields of mean zero, writing $f^\circ=f-\int_{\T^3}f$, and the norm of $\mathrm{BMO}^{-1}$ is that of \cite[Section~1]{KT}, applied to the periodic extension.

\begin{proposition}\label{prop:stab}
Let $\nu>0$, let $b$ be a smooth divergence-free field on $\T^3$, and let $\|\cdot\|$ be the norm of $L^3(\T^3)$, of $\dot H^{1/2}(\T^3)$ or of $\mathrm{BMO}^{-1}$. For every $\tau<T_*(b)$ there is $\delta>0$ such that every smooth divergence-free field $a$ on $\T^3$ with $\|a^\circ-b^\circ\|\le\delta$ has $T_*(a)>\tau$. If $T_*(b)=\infty$, there is $\delta>0$ such that every such $a$ has $T_*(a)=\infty$.
\end{proposition}

Smooth data whose lifespans tend to $0$ therefore cannot converge to $b$ in these norms, nor in any norm that controls one of them on fields of mean zero, such as the norms of $L^p$ for $3\le p\le\infty$, of $H^s$ for $s\ge\frac12$ and of $C^\alpha$. In particular, the ranges in \cref{thm:main} cannot be extended, and smooth data whose solutions blow up are not dense in any of these norms: by the second statement of \cref{prop:stab} for $b=0$, every smooth divergence-free field $a$ with $\|a^\circ\|\le\delta$ has $T_*(a)=\infty$. The proof applies \cite[Theorems~2 and~3]{KT} to periodic extensions. On $\R^3$ the first statement of \cref{prop:stab} is known in $L^3$ from Kawanago \cite[Corollary~4.1]{Kawanago}, and the second in $L^3$ from the same paper \cite[Corollary~1.2 and Proposition~4.2]{Kawanago}, in $L^3$ and $\dot H^{1/2}$ from Gallagher, Iftimie and Planchon \cite[Theorems~0.1 and~3.1]{GIP}, and in $\mathrm{BMO}^{-1}$ from Auscher, Dubois and Tchamitchian \cite{ADT}.

\Cref{sec:torus} carries out the construction of \cite{AB} on a torus of large period for any small $\chi$, \cref{sec:proof} applies it to the field \eqref{eq:chi} and proves \cref{thm:main}, and \cref{sec:stab} proves \cref{prop:stab}.

\section{The construction on a torus of large period}\label{sec:torus}

\Cref{lem:torus} below is the analogue on $\T^3_L$, uniform in $L$, of \cite[Proposition~2.1]{AB}: the periodic form of the stability in finite codimension that Alp\"oge and Buckmaster state on $\R^3$ \cite[Subsection~1.1]{AB}. We keep the notation of \cite[Sections~4--6]{AB} for the profile of \cref{thm:main}, at viscosity one. For $L\ge1$ let $\T^3_L=\R^3/L\Z^3$ and $Q_L=[-\frac L2,\frac L2)^3$, and let $\mathcal X_L=\dot H^1_{\mathrm{div}}(\T^3_L)$ be the space of $L$-periodic divergence-free fields of mean zero with the norm $\|u\|_{\mathcal X_L}=\|\nabla u\|_{L^2(Q_L)}$ \cite[(3.15)]{AB}; solutions in $\mathcal X_L$ are the mild solutions of \cite[Subsection~3.6]{AB}. For a field $f$ on $\R^3$ that vanishes outside $\bar B_{L/8}$ let $\Pi_Lf=\sum_{j\in\Z^3}f(\cdot-Lj)$; if moreover $f\in C^\infty_{c,\mathrm{div}}$, then $\Pi_Lf\in \mathcal X_L$ and $\|\Pi_Lf\|_{\mathcal X_L}=\|\nabla f\|_{L^2(\R^3)}$ \cite[(6.1)]{AB}. For maps $v\colon[0,1)\to \mathcal X_L$ let $\|v\|_\kappa=\sup_{0\le t<1}(1-t)^{1/4-\kappa}\|v(t)\|_{\mathcal X_L}$ \cite[(4.5)]{AB}.

The number $\kappa\in(0,\frac14)$ and the space $E\subset C^\infty_{c,\mathrm{div}}$ of finite dimension, whose elements vanish outside the ball $\bar B_{r_E}$ of \cite[Subsection~6.3]{AB}, are those of \cite[Proposition~4.3]{AB}; the constant $c_*>0$ of \cite[(4.4)]{AB}, the constants $C_1$ and $C_2$ of \cite[Lemmas~6.2 and~6.3]{AB}, and the number $\varepsilon_1$ of \cite[Lemma~4.8]{AB} on the spaces $\mathcal X_L$ are those of \cite[Section~6]{AB}; none of them depends on $L$. For $\sigma>0$ let $\bar u_\sigma$ be the field \cite[(5.1)]{AB} with radius $\sigma$, the field $u^*_1$ cut off at the radius $\sigma$ through a vector potential. Since $u^*_1(0)=W(0,\cdot)$ by \eqref{eq:ustar}, \cite[Lemma~5.1]{AB} gives a constant $C_3$ such that $\bar u_\sigma(0)\in C^\infty_{c,\mathrm{div}}$ vanishes outside $B_\sigma$ and
\begin{equation}\label{eq:cutoff}
\|\nabla(\bar u_\sigma(0)-W(0,\cdot))\|_{L^2}\le C_3\,\sigma^{-1/2}\qquad(\sigma>0).
\end{equation}
The approximate solution of \cite[Subsection~6.2]{AB} is $u^a=\Pi_L\bar u_{L/8}$, and $F^a$ is its residual \cite[(4.16)]{AB} in $\mathcal X_L$.

\begin{lemma}\label{lem:torus}
There are $L_0\ge1$, $\varepsilon_0>0$ and $C_0$ such that, for every $L\ge L_0$ and every $\chi\in \mathcal X_L$ with $\|\chi\|_{\mathcal X_L}\le\varepsilon_0$, there are $\gamma\in E$ with $\|\nabla\gamma\|_{L^2}\le C_0$ and a solution $u$ in $\mathcal X_L$ on $[0,1)$ with $u(0)=\Pi_L(\bar u_{L/8}(0)+\gamma)+\chi$ and
\begin{equation}\label{eq:rate}
\tfrac12c_*\,(1-t)^{-1/4}\le\|u(t)\|_{\mathcal X_L}\le C_0\,(1-t)^{-1/4}\qquad(0\le t<1).
\end{equation}
\end{lemma}

\begin{proof}
We follow the proof of \cite[Proposition~2.2]{AB} in \cite[Subsection~6.4]{AB}, with $\chi$ in place of $0$. Let $C_R=2C_2$, let $\varepsilon_0=\min\{\varepsilon_1/(2C_R^2),\,c_*/(16C_R)\}$, and choose $L_0\ge\max\{1,8r_E\}$ with
\begin{equation}\label{eq:choice}
C_2L_0^{-1/2}\le\tfrac12,\qquad C_R^2C_1L_0^{-1/2}\le\tfrac12\varepsilon_1,\qquad C_1(1+2C_R)L_0^{-1/2}\le\tfrac38c_*;
\end{equation}
these are the conditions \cite[(6.16)]{AB} with $\varepsilon_1$ and $\frac12c_*$ lowered to $\frac12\varepsilon_1$ and $\frac38c_*$, and the room left is spent on $\chi$. Let $L\ge L_0$. By the first condition of \eqref{eq:choice}, \cite[Lemma~6.3]{AB} and the Neumann series of \cite[Subsection~6.4]{AB}, the hypothesis \cite[(4.22)]{AB} of \cite[Lemma~4.8]{AB} holds on $\mathcal X_L$ for $u^a$, $E$ and $J=\Pi_L$, with the constant $C_R$. This right inverse, $u^a$ and $F^a$ are built before $\chi$ is chosen, and $\chi$ enters \cite[Lemma~4.8]{AB} only through $e^{t\Delta}\chi$, with $\|e^{t\Delta}\chi\|_\kappa\le\|\chi\|_{\mathcal X_L}$ by \cite[(4.20)]{AB}. With \cite[Lemma~6.2]{AB},
\[
d=\|e^{t\Delta}\chi-F^a\|_\kappa\le\|\chi\|_{\mathcal X_L}+C_1L^{-1/2},
\]
so that the smallness condition \cite[(4.23)]{AB}, $C_R^2d\le\varepsilon_1$, holds by the choice of $\varepsilon_0$ and the second condition. Thus \cite[Lemma~4.8]{AB} gives $\gamma\in E$ and $z$ with $\|z\|_\kappa\le2C_Rd$ \cite[(4.24)]{AB} such that $u=u^a+z$ is a solution in $\mathcal X_L$ on $[0,1)$ with $u(0)=u^a(0)+\chi+\Pi_L\gamma=\Pi_L(\bar u_{L/8}(0)+\gamma)+\chi$.

Since $\|z(t)\|_{\mathcal X_L}\le(1-t)^{\kappa-1/4}\|z\|_\kappa\le(1-t)^{-1/4}\|z\|_\kappa$, the bounds \cite[(6.5)]{AB} for $u^a$ give
\[
\|u(t)\|_{\mathcal X_L}\ge\bigl(c_*-C_1(1+2C_R)L^{-1/2}-2C_R\varepsilon_0\bigr)(1-t)^{-1/4}\ge\tfrac12c_*\,(1-t)^{-1/4},
\]
by the third condition and $2C_R\varepsilon_0\le\frac18c_*$, and $\|u(t)\|_{\mathcal X_L}\le(C_1+2C_Rd)(1-t)^{-1/4}$. At $t=0$ the residual and the time integrals in \cite[(4.16)--(4.17)]{AB} vanish, so that \cite[(4.17)]{AB} reads $z(0)-\Pi_L\gamma=\chi$, and by \cite[(6.1)]{AB}, $\|\nabla\gamma\|_{L^2}=\|\Pi_L\gamma\|_{\mathcal X_L}\le\|z\|_\kappa+\|\chi\|_{\mathcal X_L}$. These bounds are uniform in $L\ge L_0$ and in $\chi$. Since $d\le\varepsilon_0+C_1$, the lemma holds with $C_0$ depending only on $C_1$, $C_R$ and $\varepsilon_0$.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.2}}\label{sec:proof}

\begin{proof}
By the change of variables after \eqref{eq:ns}, with $m=\int_{\T^3}b$ and $x_0$ the center of $B$, we may take $\nu=1$, $b$ of mean zero and $B=B_\rho$, where $\rho$ is the radius of $B$; the constants $c$ and $C$ at viscosity $\nu$ are $\nu^{3/4}$ times those found below.

\emph{Step 1: the radius $D$ and the period $L$.} Let $\varepsilon_0$, $L_0$ and $C_0$ be as in \cref{lem:torus}, and fix $D>0$ with $C_3D^{-1/2}\le\frac12\varepsilon_0$. Let $A=\max\{D,r_E\}$, and let $L_1\ge\max\{L_0,8A\}$ be such that, for $L\ge L_1$,
\[
L^{-1/2}\bigl(\|\nabla b\|_{L^2(\T^3)}+\sqrt8\,C_3\bigr)\le\tfrac12\varepsilon_0,\qquad A/L<\rho.
\]
For $L\ge L_1$ let $\chi$ be the field \eqref{eq:chi}. The field $b_L$ is smooth, $L$-periodic, divergence-free and of mean zero, and $\bar u_D(0)-\bar u_{L/8}(0)\in C^\infty_{c,\mathrm{div}}$ vanishes outside $\bar B_{L/8}$, so that $\chi\in \mathcal X_L$ by \mbox{\cite[(6.1)]{AB}}, and by the change of variables $y=Lx$ in \cite[(3.15)]{AB}, by \cite[(6.1)]{AB} and by \eqref{eq:cutoff} for the radii $D$ and $L/8$,
\[
\|\chi\|_{\mathcal X_L}\le L^{-1/2}\|\nabla b\|_{L^2(\T^3)}+C_3D^{-1/2}+C_3(L/8)^{-1/2}\le\varepsilon_0.
\]

\emph{Step 2: the solution on $\T^3_L$.} For $L\ge L_1$, \cref{lem:torus} for the field \eqref{eq:chi} gives $\gamma_L\in E$ with $\|\nabla\gamma_L\|_{L^2}\le C_0$ and a solution $u_L$ in $\mathcal X_L$ on $[0,1)$ that satisfies \eqref{eq:rate}, with $u_L(0)=\Pi_L(\bar u_{L/8}(0)+\gamma_L)+\chi=b_L+\Pi_Lh_L$, where $h_L=\bar u_D(0)+\gamma_L$. Since $E$ has finite dimension and $\|\nabla\cdot\|_{L^2}$ is a norm on it, the fields $\gamma_L$ lie in a bounded subset of $E$. Hence the fields $h_L$ vanish outside $\bar B_A$ and are bounded in every $L^p(\R^3)$ and in $\dot H^1(\R^3)$, uniformly in $L$.

\emph{Step 3: return to $\T^3$.} Let $T=L^{-2}$ and $r=1/L$. The field $\tilde h_L=L\,h_L(L\,\cdot)$ vanishes outside $\bar B_{Ar}$, where $Ar<\rho$ and $Ar\le\frac18$, so that the translates in $H=\Pi_1\tilde h_L$ have disjoint supports. Let $w(t,x)=Lu_L(L^2t,Lx)$. By \cite[(3.21)]{AB}, as in \cite[Subsection~6.4]{AB}, $w$ is a solution in $\dot H^1_{\mathrm{div}}(\T^3)$ on $[0,T)$ with datum $w(0)=b+H$. This datum is smooth, so that $w$ is a smooth solution on $[0,T)\times\T^3$ \cite[Lemma~2.3]{AB}. By \cite[(3.21)]{AB}, $\|\nabla w(t)\|_{L^2(\T^3)}=L^{1/2}\|u_L(L^2t)\|_{\mathcal X_L}$, and $L^{1/2}(1-L^2t)^{-1/4}=(T-t)^{-1/4}$, so that \eqref{eq:rate} becomes
\[
\tfrac12c_*\,(T-t)^{-1/4}\le\|\nabla w(t)\|_{L^2(\T^3)}\le C_0\,(T-t)^{-1/4}\qquad(0\le t<T).
\]
A smooth solution on $[0,T]\times\T^3$ has bounded gradient, so that $T_*(w(0))=T$.

Since $Ar<\rho$, $w(0)=b$ outside $B_\rho$. By \eqref{eq:scaling} with $h=h_L$, for which $h_r=\tilde h_L$, the norms $\|H\|_{L^p(\T^3)}$ and $\|\nabla H\|_{L^2(\T^3)}$ are $r^{3/p-1}\|h_L\|_{L^p(\R^3)}$ and $r^{-1/2}\|\nabla h_L\|_{L^2(\R^3)}$, and by interpolation $\|H\|_{H^s}\le\|H\|_{L^2}^{1-s}\|H\|_{H^1}^{s}\le C'r^{1/2-s}$ for $0\le s\le1$, with $C'$ independent of $L$, while $\|H\|_{H^s}\le\|H\|_{L^2}\le C'r^{1/2}$ for $s<0$. For a sequence $L_n\to\infty$ with $L_n\ge L_1$, the data $u_n=w(0)$ for $L=L_n$ therefore have the properties stated in \cref{thm:main}, with $T_n=L_n^{-2}$, $c=\frac12c_*$ and $C=C_0$, which depend only on the profile.
\end{proof}

\begin{remark}\label{rem:wsp}
The data $u_n$ converge to $b$ also in $W^{s,p}(\T^3)$ for $1\le p<3$ and $0\le s<3/p-1$, with the Slobodeckij norm for non-integer $s$; for $s=0$ and for $p=2$ this is contained in \cref{thm:main}. Indeed, by the reduction at the start of the proof and by Step~3, $\|\nabla^j(u_n-b)\|_{L^p(\T^3)}=\nu\,r_n^{3/p-1-j}\|\nabla^jh_{L_n}\|_{L^p(\R^3)}$ for every integer $j\ge0$, where $r_n=1/L_n$ and the fields $h_{L_n}$ lie in a bounded subset of the finite-dimensional affine space $\bar u_D(0)+E$ of smooth fields; for non-integer $s$ one interpolates between neighboring integers.
\end{remark}

\section{Proof of \texorpdfstring{\cref{prop:stab}}{Proposition 1.3}}\label{sec:stab}

Fields on $\T^3$ are identified with their periodic extensions. For $R>0$ let $\mathrm{BMO}^{-1}_R$ and $X_R$ be the local versions of $\mathrm{BMO}^{-1}$ and of the space $X$ of \cite[(3)]{KT}, in which only balls of radius at most $R$, and times below $R^2$, enter \cite[Section~1]{KT}; the norm of $X_R$ bounds $\sup_{0<t<R^2}t^{1/2}\|u(t)\|_{L^\infty}$.

\begin{proof}
\emph{Reductions.} By the change of variables after \eqref{eq:ns}, applied to $a$ and to $b$ with their own means, and since the three norms are homogeneous, we may take $\nu=1$ and $a$, $b$ of mean zero. On fields $f$ of mean zero, $\|f\|_{\mathrm{BMO}^{-1}}\le C\|f\|_{L^3}\le C\|f\|_{\dot H^{1/2}}$. The second inequality is the Sobolev embedding. For the first, let $w(t)=e^{t\Delta}f$ and $I=|B(x,R)|^{-1}\int_0^{R^2}\!\int_{B(x,R)}|w|^2$. At radii $R\le1$ the ball $B(x,R)$ meets at most $27$ cells and the heat flow contracts $L^3(\T^3)$, so that, by H\"older's inequality, $I\le|B(x,R)|^{-2/3}R^2\sup_t\|w(t)\|_{L^3(B(x,R))}^2\le C\|f\|_{L^3(\T^3)}^2$. At radii $R\ge1$, $I\le C\|f\|_{L^2(\T^3)}^2$, because $\|w(t)\|_{L^2(\T^3)}\le e^{-4\pi^2t}\|f\|_{L^2(\T^3)}$ and a ball of radius $R$ meets at most $CR^3$ cells. So we may take $\|\cdot\|$ to be the norm of $\mathrm{BMO}^{-1}$.

\emph{Small data.} By \cite[Theorems~2 and~3]{KT} there is $\varepsilon>0$ such that, for every $R>0$, divergence-free data $u_0$ with $\|u_0\|_{\mathrm{BMO}^{-1}_R}\le\varepsilon$ have a unique small solution in $X_R$, and data with $\|u_0\|_{\mathrm{BMO}^{-1}}\le\varepsilon$ a unique small solution in $X$, for all times. Their proof, through the fixed-point form \cite[(11)]{KT} of the equations, \cite[Lemmas~3.1 and~3.2]{KT} and the bound \cite[(22)]{KT} for the heat flow, shows also, after $\varepsilon$ is decreased, that the small solutions $u$, $\tilde u$ from two such data satisfy
\begin{equation}\label{eq:lip}
\sup_{0<t<R^2}t^{1/2}\|u(t)-\tilde u(t)\|_{L^\infty}\le K\,\|u_0-\tilde u_0\|_{\mathrm{BMO}^{-1}_R},
\end{equation}
with $K$ independent of $R$ by scaling. For smooth periodic data the small solution is periodic, by uniqueness, and it is the smooth solution $v$, which solves \cite[(11)]{KT} because its pressure is periodic and the operators there act on periodic fields as the Fourier multipliers of the torus. The two agree for small times, where $v$ is small in $X_{R'}$ as $\|v\|_{X_{R'}}\le2R'\sup_{t<R'^2}\|v(t)\|_{L^\infty}$, and then, by continuity in $R'$, as long as $v$ exists below $R^2$. And $v$ exists below $R^2$, since $t^{1/2}\|v(t)\|_{L^\infty}$ is then bounded and $\frac{d}{dt}\|\nabla v\|_{L^2}^2\le\|v\|_{L^\infty}^2\|\nabla v\|_{L^2}^2$, so that Gr\"onwall's inequality, applied from a positive time, keeps $\|\nabla v\|_{L^2}$ bounded and the local theory in $H^1$ recalled in \cite[Appendix~A.2]{AB} continues $v$. In the global case this holds for all times.

\emph{Finite times.} Let $V$ be the solution from $b$, let $0<\tau<T_*(b)$ and $M=\max_{[0,\tau]}\|V(t)\|_{L^\infty}$, and fix an integer $N\ge1$ such that $RM\le\frac12\varepsilon$ for $\theta=\tau/N$ and $R=(2\theta)^{1/2}$. By the maximum principle for the heat equation, $\|f\|_{\mathrm{BMO}^{-1}_R}\le R\|f\|_{L^\infty}$. Let $a$ be smooth, divergence-free and of mean zero, with $\|a-b\|_{\mathrm{BMO}^{-1}}\le\delta\le\frac12\varepsilon$, and let $u$ be its solution. Suppose that, for some $0\le j<N$, $u$ exists on $[0,j\theta]$ and $d_j=\|u(j\theta)-V(j\theta)\|_{\mathrm{BMO}^{-1}_R}\le\frac12\varepsilon$. Then $u(j\theta)$ and $V(j\theta)$ have norms at most $\varepsilon$ in $\mathrm{BMO}^{-1}_R$, so that $u$ exists on $[0,j\theta+2\theta)$, and \eqref{eq:lip} at $t=\theta$ gives $e_{j+1}=\|u((j+1)\theta)-V((j+1)\theta)\|_{L^\infty}\le\theta^{-1/2}Kd_j$. Here $d_0\le\delta$ and $d_j\le Re_j$ for $j\ge1$, so that $e_j\le(\sqrt2K)^{j-1}\theta^{-1/2}K\delta$. For $\delta$ small, depending on $\varepsilon$, $N$ and $K$, the induction runs to $j=N-1$: then $u$ exists on $[0,(N+1)\theta)$, so that $T_*(a)>\tau$, and
\[
\|u(\tau)-V(\tau)\|_{L^\infty}\le(\sqrt2K)^{N-1}\theta^{-1/2}K\,\delta.
\]

\emph{Global solutions.} Let $T_*(b)=\infty$. By the energy equality $\|V(t)\|_{L^2}^2+2\int_0^t\|\nabla V\|_{L^2}^2=\|b\|_{L^2}^2$, the norm $\|\nabla V(\tau)\|_{L^2}$ is as small as we please for some $\tau>0$; we take it so small that $\|V(\tau)\|_{\mathrm{BMO}^{-1}}\le C\|V(\tau)\|_{L^3}\le C\|\nabla V(\tau)\|_{L^2}\le\frac12\varepsilon$. For $\delta$ small, the preceding paragraph gives, for every $a$ as there, $T_*(a)>\tau$ and $\|u(\tau)-V(\tau)\|_{\mathrm{BMO}^{-1}}\le C\|u(\tau)-V(\tau)\|_{L^\infty}\le\frac12\varepsilon$. Then $\|u(\tau)\|_{\mathrm{BMO}^{-1}}\le\varepsilon$, and by \cite[Theorem~2]{KT} the solution from $u(\tau)$ exists for all times, so that $T_*(a)=\infty$.
\end{proof}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.2 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}